\documentclass[11pt,a4paper]{article}
\usepackage[top=26mm,bottom=26mm,left=26mm,right=26mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,fancyhdr}

\newcommand{\proofname}{Proof}
\newenvironment{proof}[1][\proofname]{\par\smallskip\noindent{\bfseries #1.}\enspace}{\unskip\nobreak\hfill$\square$\par\medskip}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{12}{10.95}{8}{8}
\DeclareMathSizes{14.4}{10.95}{8}{8}
\DeclareMathSizes{17.28}{10.95}{8}{8}
\definecolor{teal}{HTML}{075956}
\definecolor{navy}{HTML}{17334B}
\definecolor{slate}{HTML}{4A6071}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}

\hypersetup{pdfauthor={Enzhe Cai, Miya Cai, Xianzhou Cai},pdftitle={Uniform linear transversal bounds and sharp characteristic thresholds in the set algebra}}
\renewcommand{\baselinestretch}{1.045}
\allowdisplaybreaks
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\J}{\mathcal{J}}
\newcommand{\id}[1]{{\small\color{teal}\mbox{\normalfont #1}}}
\makeatletter
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep{\bfseries\color{teal}#1 #2.}]\normalfont}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep{\bfseries\color{teal}#1 #2 (#3).}]\normalfont}
\makeatother
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{main}{Theorem}
\renewcommand{\themain}{\Alph{main}}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\topdeg}{\rho}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}Uniform linear transversal bounds and sharp\\[3pt]characteristic thresholds in the set algebra\par}
\vspace{9pt}
{\large Enzhe Cai\textsuperscript{1}\qquad Miya Cai\qquad Xianzhou Cai\par}
{\small \textsuperscript{1}Independent Researcher\qquad Contact\enspace\href{mailto:caixianzhou@gmail.com}{caixianzhou@gmail.com}\par}
\vspace{3pt}
{\small\color{slate}5 January 2027\par}
\end{center}
\begin{abstract}
For two nonzero homogeneous forms of degrees $m,n\ge1$ with zero product in the set algebra, we study the minimum size of a set meeting both supports. We prove a bound $C_m n$ in characteristic zero and in every characteristic $p>m+n$, with $C_m$ independent of the field. For every prime $p\le m+n$, finite examples have unbounded transversal number. The main step in the intermediate range uses a rank test for contractions on disjoint sets of coordinates. Full rank after bounded deletions forces a nonzero product of $(p-1)$st powers. Failure gives a degree reduction. We also prove a $9n-1$ bound for $m=2$ and determine the exact characteristic threshold for uniform boundedness under $F^e=0$.
\end{abstract}

\section{The problem and the results}
Write $[E]^d$ for the $d$-element subsets of a set $E$. Over a field $K$ consider the graded algebra
\[
 \mathcal A(E,K)=\bigoplus_{d\ge0} K^{[E]^d},\qquad
 (FG)(S)=\sum_{I\subseteq S}F(I)G(S\setminus I).
\]
A form of degree $d$ is extended by zero off $[E]^d$. We write $x_I=\prod_{i\in I}x_i$ for a basis monomial on a finite set. The variables commute and $x_i^2=0$. On infinite sets formal sums within one degree can have arbitrary support. Each product coefficient is still a finite sum.

A transversal meets every member of $\supp F=\{I:F(I)\ne0\}$. Write $\tr(F)$ for the smallest size of a finite transversal, or $\infty$ if none exists. Use $\tr(F,G)$ for the union of the two supports. Following Pouzet \cite{Pouzet}, with the field specified, let
\[
 \tau_K(m,n)=\sup\{\tr(F,G): |E|\ge m+n,\ 
 0\ne F\in K^{[E]^m},\ 0\ne G\in K^{[E]^n},\ FG=0\}.
\]
The supremum ranges over all ground sets, including infinite ones. For $k\ge1$ and $e\ge2$ let $\eta_K(k,e)$ be the supremum of $\tr(F)$ over all degree-$k$ forms on arbitrary sets satisfying $F^e=0$. A matching is a finite collection of pairwise disjoint support sets. Put $p=\operatorname{char}K$, allowing $p=0$.

\begin{main}\label{thm:A}
For every $m\ge1$ there is an integer $C_m$ such that for all $n\ge1$ and all fields $K$,
\[
\begin{aligned}
 p=0\ \text{or}\ p>m+n
 &\quad\Longrightarrow\quad (m+1)(n+1)-2\le\tau_K(m,n)\le C_m n,\\
 0<p\le m+n &\quad\Longrightarrow\quad \tau_K(m,n)=\infty .
\end{aligned}
\]
The second assertion already holds on finite ground sets.
\end{main}
\renewcommand{\themain}{B}
\begin{main}\label{thm:B}
Let $n\ge1$. If $p=0$ or $p>n+2$, then
\[
             3n+1\le\tau_K(2,n)\le 9n-1 .
\]
The upper bound improves to $6n+1$ if $p=0$ or $p>2n+2$. If $K$ contains a primitive cube root of unity, we also have $\tau_K(2,n)\ge4n-(n\bmod 2)$.
\end{main}
\renewcommand{\themain}{\Alph{main}}

\begin{main}\label{thm:C}
For $k\ge1$ and $e\ge2$,
\[
 \eta_K(k,e)<\infty \quad\Longleftrightarrow\quad p=0\ \text{ or }\ p>ke.
\]
The same criterion holds for bounded matching size. In the finite range we have $k(e-1)\le\eta_K(k,e)\le C_k k(e-1)$.  Let $r\ge1$. If $p=0$ or $p>2r+2$, then
\[
                     \eta_K(2,r+1)\le4r .
\]
Equality holds if $K$ contains a primitive cube root of unity.
\end{main}

\begin{corollary}[Cubic estimates]\label{cubic}
For $n\ge1$, $\tau_K(3,n)\le93n-2$ if $p=0$ or $p>3n+2$, and $\tau_K(3,n)\le74n$ if $p=0$ or $p>6n+1$. For $e\ge2$, $\eta_K(3,e)\le84(e-1)-3$ if $p=0$ or $p>3e$.
\end{corollary}
\subsection{Prior work and scope}
Pouzet \cite[Section~1.3.1 and Lemma~4.1]{Pouzet} proved finiteness in characteristic zero and gave the row construction behind the lower bound. Khrulev \cite[Ch.~04, Lemmas~2.1 and~4.1, Theorem~4.2]{Khrulev} developed a deletion identity and a derivation argument for the quotient by finitely covered forms. Cai \cite{CaiLinear} proved linear growth for fixed first degree in characteristic zero, including the quadratic bounds $4r$ and $6n+1$. We track the integers inverted in these arguments. The new issue in Theorem~\ref{thm:A} is the exact characteristic range together with a bound uniform across fields. Section~2 also gives an independent qualitative argument by compactness.

Hadfield \cite{HadPair,HadQ} obtained stronger characteristic-zero estimates, in particular $\lfloor(24n-9)/5\rfloor$ for $n\ge3$ \cite[Theorem~1]{HadQ}. Our focus in Theorem~\ref{thm:B} is the interval $n+2<p\le2n+2$. Here Theorem~\ref{thm:C} rules out any uniform bound from the power condition alone. We combine Hadfield's paired substitution with a choice of rows on a nonzero power, a symmetric completion of the remaining matrix and a final use of the original product. The argument treats finite fields by scalar extension.

The matching problem in Theorem~\ref{thm:C} also occurs in digit-change estimates. In positive characteristic Moenius \cite[Section~5, Proposition~5.4]{Moenius} gives a quantitative result for $p>1+2^k(e-1)$, and Cai \cite[Section~6]{CaiShift} gives a Ramsey argument with $p>e^{2^{k-1}}$. We obtain linear dependence on $e$ down to the exact threshold, at the cost of a rapidly growing constant in $k$.

\subsection{Why the intermediate range needs a separate argument}
Deleting a support set of $G$ gives a form with vanishing $(n+1)$st power. A matching induction works when $p>m!n+1$. But when $p\le m(n+1)$, the power condition by itself allows arbitrarily large transversals by Theorem~\ref{thm:C}. We retain an annihilator of degree at most $n$ through every deletion. A truncated polynomial argument then rules out robust full rank, and a maximal minor replaces a generator by products of lower-degree forms. This gives a bound proportional to $p$, which suffices throughout the remaining interval $m+n<p\le m!n+1$. For comparison, the problem of a single square-zero cubic over a characteristic-zero field is studied in \cite{Cubic}.
\section{Deletion and finite transversals}
For finite $Y\subseteq E$ and $I\subseteq Y$ put $F^{[I]}_Y(U)=F(I\cup U)$ for $U$ disjoint from $Y$, extending by zero elsewhere. Write $F_{-Y}=F^{[\emptyset]}_Y$ and $F_I=F^{[I]}_I$. Deletion commutes with products. Grouping the partitions according to the first part inside $Y$ gives
\begin{equation}\label{eq:link}
 (FG)^{[I]}_Y=\sum_{J\subseteq I} F^{[J]}_Y G^{[I\setminus J]}_Y .
\end{equation}

\begin{lemma}\label{lem:delete}
If $FG=0$, $G$ has degree $n$ and $G(Y)\ne0$, then $(F_{-Y})^{n+1}=0$ in every characteristic.
\end{lemma}
\begin{proof}
Following \cite[Ch.~04, Lemma~2.1]{Khrulev}, put $H=F_{-Y}$. We prove $H^{|I|+1}G^{[I]}_Y=0$ for $I\subseteq Y$. For $I=\emptyset$ this is deletion. Otherwise multiply \eqref{eq:link} by $H^{|I|}$. For $J\ne\emptyset$ the exponent is at least $|I\setminus J|+1$, so induction kills that summand. The term $J=\emptyset$ gives the claim. Take $I=Y$ and cancel the nonzero scalar $G(Y)$.
\end{proof}

Let $\J$ consist of elements whose support admits a finite transversal. This is a homogeneous ideal. Unions of transversals handle sums, and a transversal of one factor hits each nonzero product coefficient. Each homogeneous part inherits the transversal. No nonzero scalar belongs to $\J$. For finite $Y$, the difference $F-F_{-Y}$ belongs to $\J$.

\subsection{Detecting a form with a derivation}
Call $N\ge0$ admissible if $p=0$ or $p>N$. Equivalently, $1,\ldots,N$ are units in $K$. We use the link derivations of \cite[Ch.~04, Lemma~4.1]{Khrulev}. For related derivation criteria see \cite[Theorem~2.2 and Example~2.3]{ESS} and \cite[Example~2.3]{BSV}. The elimination step below keeps the divisors within the degree of the input.

\begin{lemma}\label{a:detect}
Let $f$ be homogeneous of admissible degree $N>0$ with $f\notin\J$. There is a $K$-linear derivation $D$ preserving $\J$, lowering degrees by some $d\ge1$, with $Df\notin\J$. Such a derivation vanishes below degree $d$.
\end{lemma}
\begin{proof}
For a finite family $S$ of forms of degree $d\ge1$, let $B=B(d,S)$ be the graded subalgebra generated by $\J$, all forms of degree below $d$, and $S$. If a degree-$d$ form $u$ lies outside $B_d$, choose a linear functional $\phi$ on degree $d$ killing $B_d$ with $\phi(u)=1$. Extend a basis of $B_d$ first by $u$ and then to a basis of the entire degree to obtain it. Extend $\phi$ by zero on other degrees. It ignores finite deletions since it kills $\J$. Moreover
\[
 \phi(FG)=F(\emptyset)\phi(G)+G(\emptyset)\phi(F).
\]
Indeed contributions of positive degrees adding to $d$ belong to $B_d$. Put $(DF)(T)=\phi(F_T)$. In \eqref{eq:link} take $Y=I=T$ and apply this rule to each term. Since $F^{[J]}_T=(F_J)_{-T}$, we obtain
\[
 D(FG)(T)=\sum_{J\subseteq T}
 \bigl(F(J)DG(T\setminus J)+DF(J)G(T\setminus J)\bigr).
\]
Thus $D$ is a derivation of degree $-d$. If $C$ covers $F$ and $T$ avoids $C$, then $C$ covers $F_T$, so $DF(T)=0$. Consequently $D$ preserves $\J$. We have $Du=1$ and $D(B)\subseteq\J$, since $D$ kills the generators of degree below $d$ and those in $S$.

Suppose every such derivation sends $f$ into $\J$. We show that $f\in B(d,S\cup\{u\})$ implies $f\in B(d,S)$. If $u\in B_d$ or $d>N$, the extra generator is redundant in degree $N$. Otherwise collect the monomials of a homogeneous expression for $f$ which use $u$ at least once. This gives $f=a+ub$ with $a\in B_N$ and $b$ of degree $N-d$. The form $b$ may still involve $u$. Applying $D$ gives $b+uDb\in\J$.

For $v$ homogeneous of degree $t$, if $j\ge1$, $j+t\le N$ and $jv+uDv\in\J$, then $v\in\J$. Indeed if $t<d$ then $Dv=0$. Otherwise differentiate to obtain
\[
                    (j+1)Dv+uD^2v\in\J .
\]
Since $(j+1)+(t-d)\le N$, induction on $t$ gives $Dv\in\J$. Division by $j$ proves the claim, also in the base case. Apply this to $b$ with $j=1$. Hence $ub\in\J\subseteq B$ and $f\in B$.

Start with $f\in B(N+1,\emptyset)$. Every expression in $B(d+1,\emptyset)$ uses only finitely many degree-$d$ generators outside $\J$, so belongs to $B(d,S)$ for a finite $S$. Remove them one at a time. Descending to $d=1$ gives $f\in B(1,\emptyset)$. All positive-degree forms there belong to $\J$, a contradiction.
\end{proof}

\begin{proposition}\label{a:prod}
If $m+n$ is admissible and $f,g$ are homogeneous of degrees $m,n\ge0$ outside $\J$, then $fg\notin\J$.
\end{proposition}
\begin{proof}
Induct on $m+n$. A scalar factor is nonzero and can be cancelled. Otherwise apply Lemma~\ref{a:detect} to $f$. Let $r,s$ be the last indices for which $D^r f,D^s g$ respectively lie outside $\J$. They exist since degrees decrease, and $r\ge1$, $s\ge0$. In the iterated Leibniz rule every term except the one at $r$ contains a factor in $\J$. Thus
\[
 D^{r+s}(fg)\equiv \binom{r+s}{r}(D^r f)(D^s g)\pmod{\J}.
\]
Since $(r+s)d\le m+n$, the binomial coefficient is invertible. The product on the right lies outside $\J$ by induction since its total degree is lower. If $fg\in\J$, the left side belongs to $\J$, a contradiction.
\end{proof}

\subsection{From one pair to all fields}
Suppose $m+n$ is admissible, $f,g$ are nonzero and $fg=0$. Choose $Y\in\supp g$ and an inclusion-minimal $I\subseteq Y$ with $g^{[I]}_Y\notin\J$. Such a set exists since $g^{[Y]}_Y$ is a nonzero scalar. In \eqref{eq:link} every term with $J\ne\emptyset$ belongs to $\J$. Hence $f_{-Y}g^{[I]}_Y\in\J$. Proposition~\ref{a:prod} applies in total degree $m+n-|I|$, so $f_{-Y}\in\J$ and $f\in\J$. Exchange the factors and take the union of the two covers.

If no uniform bound exists, for each positive integer $i$ choose a field $K_i$ in which $m+n$ is admissible and such a pair $f_i,g_i$ on $E_i$ with no common transversal of size at most $i$. Extend the cofinite filter to an ultrafilter $\mathcal U$ by Zorn's lemma. We say that a property holds almost everywhere if its index set belongs to $\mathcal U$. Form $K=\prod_{\mathcal U}K_i$ and $E=\prod_{\mathcal U}E_i$ by identifying sequences agreeing almost everywhere. A nonzero class in $K$ is invertible by taking inverses where defined. Each of $1,\ldots,m+n$ stays nonzero.

Fix a representative of each point of $E$ and denote its $i$th coordinate by $\pi_i$. On any fixed finite subset these maps are injective almost everywhere, by intersecting the finitely many pairwise inequality sets. Set $f(S)=[f_i(\pi_i S)]$ and likewise for $g$. For fixed $S$ the subsets and complements correspond almost everywhere. This gives homogeneity and $fg=0$. Enumerate an edge of $f_i$ in $m$ positions for each $i$. The resulting sequences give $m$ distinct classes. Their representatives agree simultaneously with the original sequences almost everywhere. Thus $f$ is nonzero, as is $g$ by the same argument.

A finite common transversal $C$ exists by the preceding argument. For $i\ge |C|$ choose a support edge of either factor avoiding $\pi_i C$. One side occurs almost everywhere by the ultrafilter property. On that side repeat the construction with its fixed number of positions, filling unused coordinates arbitrarily. Each resulting point differs from every member of $C$ almost everywhere. We obtain an edge avoiding $C$, a contradiction.

\subsection{Finite obstructions and the row construction}
Suppose $0<p\le m+n$ and fix a proposed bound $b$. Take two disjoint rows of $b+m+n+1$ points each. Let $L$ be the sum of the variables in the first row and let $D_j$ be the sum of all degree-$j$ monomials on the second row, with $D_0=1$. The coefficient of $L^a$ on each $a$-set of its row is $a!$, by ordering its points. In particular $L^p=0$. Set
\[
 a=\min(m,p-1),\qquad F=L^aD_{m-a},\qquad G=L^{p-a}D_{n-p+a}.
\]
Both $a$ and $p-a$ are between $1$ and $p-1$. The second is at most $n$, since it is either $1$ or $p-m$. The factors are nonzero, of the prescribed degrees, and their product vanishes. After deleting any $b$ points one can still choose $a$ points in the first row and $m-a$ in the second. Their union supports $F$, so there is no such bound.

For the lower bound assume $n$ admissible. Use Pouzet's example \cite[Lemma~4.1]{Pouzet} with the weights of \cite[pp.~3, 6]{HadQ}. Take $m$ rows, each with $n$ red and $n$ blue points. Let $F$ be the product of the row sums and $G$ the sum of forms supported on the $n$-sets of individual rows. Give such a set with $i$ red points weight
\[
 b_i=(-1)^i i!(n-i)! .
\]
All weights are nonzero. Multiplying the form of one row by its row sum gives zero, since an $(n+1)$-set has $1\le j\le n$ red points and $j b_{j-1}+(n+1-j)b_j=0$. Thus $FG=0$. A transversal of $F$ contains an entire row since otherwise one could select a missed point in every row. To hit $G$ one needs at least $n+1$ points per row. These conditions suffice together, giving exactly
\[
             2n+(m-1)(n+1)=(m+1)(n+1)-2 .
\]
Here $2mn\ge m+n$. This proves the lower bound in Theorem~\ref{thm:A} and the first lower bound in Theorem~\ref{thm:B}.

\section{Deletion, mixed products and truncated duality}\label{lin:dual-sec}

We first work on a finite ground set. For the upper bound we may extend
$K$ to its algebraic closure. Coefficient equalities and supports are
preserved, and a transversal obtained over the extension also covers the
original supports. We may therefore assume the field infinite whenever
we need to avoid finitely many polynomial zero sets.

For finite $T$ write $F=\sum_{I\subseteq T}x_I F_T^{[I]}$, where
$F_T^{[I]}(S)=F(I\cup S)$ for $S\subseteq E\setminus T$. Put
$F_{-T}=F_T^{[\emptyset]}$. Grouping the disjoint convolution by its
intersection with $T$ gives
\begin{equation}\label{lin:link}
 (FG)_T^{[J]}=\sum_{I\subseteq J}F_T^{[I]}G_T^{[J\setminus I]}.
\end{equation}
Deletion is an algebra homomorphism. If $FG=0$ and $G\ne0$, choose an
inclusion-minimal $J\subseteq T$ for which $G_T^{[J]}\ne0$, whenever
such a $J$ exists. Then every term in \eqref{lin:link} with
$I\ne\emptyset$ vanishes, so
\begin{equation}\label{lin:minimum}
 F_{-T}G_T^{[J]}=0.
\end{equation}
For a nonzero homogeneous $G$, such a $J$ exists by taking a support
set of $G$ and its intersection with $T$. Its degree after taking the
section is at most $\deg G$. In degree zero the nonzero section is a
scalar, forcing $F_{-T}=0$.

\begin{lemma}[Mixed deletion]\label{lin:mixed}
Let $W$ be homogeneous with $W(X)\ne0$, and suppose $V_iW=0$ for every
$i$. Any product of $|X|+1$ of the forms $(V_i)_{-X}$, with repetitions
allowed, is zero.
\end{lemma}
\begin{proof}
In $\A(E\setminus X)$ let $\mathcal I$ be the ideal
generated by the $(V_i)_{-X}$ and set $w_J=W_X^{[J]}$. We prove
$\mathcal I^{|J|+1}w_J=0$ for $J\subseteq X$. The empty case follows by
deletion. For the inductive step \eqref{lin:link} gives
\[
 (V_i)_{-X}w_J=-\sum_{\emptyset\ne B\subseteq J}
                 (V_i)_X^{[B]}w_{J\setminus B}.
\]
Multiplication by any element of $\mathcal I^{|J|}$ kills the right
side by induction, since $|J|\ge |J\setminus B|+1$. As this holds for
each generator, it proves the claim. Take $J=X$ and cancel the nonzero
scalar $w_X=W(X)$.
\end{proof}

For one $V_i$ this is Khrulev's coefficient test \cite{Khrulev}. The
choice $V_1=F$, $W=G$ also yields the usual power vanishing condition.
The next lemma uses the original zero product directly.

\begin{lemma}[Truncated duality]\label{lin:dual}
Suppose $\operatorname{char}K=p>0$ and $U_1,\ldots,U_t$ are homogeneous
of positive degrees. Let $h\ne0$ be an ordinary polynomial of total
degree at most $m$, and let $G$ be homogeneous of degree $e$ with
$G(Y)\ne0$ and $m+e<p$. If
\begin{equation}\label{lin:topoutside}
 \prod_{i=1}^t ((U_i)_{-Y})^{p-1}\ne0,
\end{equation}
then $h(U_1,\ldots,U_t)G\ne0$.
\end{lemma}
\begin{proof}
Put $H_i=(U_i)_{-Y}$. Choose a support set $S$ of the product in
\eqref{lin:topoutside}. It is disjoint from $Y$, and the coefficient of
$S\cup Y$ after multiplication by $G$ equals the coefficient at $S$
times $G(Y)$. Indeed, the deleted factors supply no points of $Y$.
Thus $\prod_i H_i^{p-1}G\ne0$.

The ideal generated by the $x_y$ for $y\in Y$ has $(e+1)$st power zero.
Each $U_i-H_i$ belongs to this ideal. Expand the preceding nonzero
product using $H_i=U_i-(U_i-H_i)$. Some nonzero summand contains at most
$e$ difference factors. Hence there is a multi-index $\alpha$ with
$0\le\alpha_i\le p-1$, $\sum_i(p-1-\alpha_i)\le e$, and
$U^\alpha G\ne0$.

Use the monomial order that compares total degree first and then
lexicographic order. Choose the largest $\alpha$ for which
$U^\alpha G\ne0$. Such exponents form a finite set because $U_i^p=0$.
This vanishing follows from Frobenius and the square-zero variables.
Writing $\topdeg=(p-1,\ldots,p-1)$, the preceding paragraph implies
that the total degree of the chosen $\alpha$ is at least $|\topdeg|-e$. Thus each $\alpha_i\ge p-1-e\ge m$.
Let $\beta$ be the smallest exponent in the support of $h$ under the
same order. Then $\alpha-\beta$ is coordinatewise nonnegative.
For every other exponent $\gamma$ in $h$, the exponent
$\alpha-\beta+\gamma$ is strictly larger than $\alpha$, so its
product with $G$ vanishes. Consequently
\[
 U^{\alpha-\beta}h(U)G=h_\beta U^\alpha G\ne0 .
\]
This proves the claim.
\end{proof}

\section{A finite matrix test for forms of one degree}\label{lin:grid-sec}
Work over an infinite field. For a degree-$h$ form $U$, let
$\widetilde U$ be the symmetric multilinear function whose value on
coordinate vectors $e_{x_1},\ldots,e_{x_h}$ is
$U(\{x_1,\ldots,x_h\})$ when the points are distinct and zero otherwise.
No factorial enters this definition. We use it on vectors supported on
different, disjoint axes.

Given $a$ forms $U_1,\ldots,U_a$ of degree $h$ and $a,q\ge1$, take
pairwise disjoint point sets $B_1,\ldots,B_{h-1},C$. On $B_k$ take
$q$ vectors $v_{k,1},\ldots,v_{k,q}$, allowing overlapping supports
within one axis. The matrix has $N=aq^{h-1}$ rows and entries
\begin{equation}\label{lin:grid}
 M_{(i,j_1,\ldots,j_{h-1}),x}
 =\widetilde U_i(v_{1,j_1},\ldots,v_{h-1,j_{h-1}},e_x),
 \qquad j_k\in[q],\quad x\in C.
\end{equation}
The family has full rank at width $q$ if some choice has row rank $N$.
Such a choice is a witness. For $h=1$ this means that the coefficient
rows of the linear forms are independent. Empty families require no
test. Reducing $q$ preserves full rank by taking a subset of the rows.

This test is related to bounded strength and small high-rank subtensors
\cite{BDE,BDE2,Karam,DK}. We give the argument for disjoint coordinate
axes directly.

\begin{lemma}[Elimination from a maximal minor]\label{lin:failure}
Let $r$ be the largest rank attained by \eqref{lin:grid}, with axes, vectors and final columns all allowed to vary. A nonzero $r$-minor can be witnessed on at most $hr$ points. If $r<N$ and $h!$ is invertible, after deletion of at most $hr$ points one generator belongs to the subalgebra generated by the other restricted forms and at most $(h-1)(r+1)^2$ homogeneous forms of degrees $1,\ldots,h-1$.
\end{lemma}
\begin{proof}
Use the empty determinant if $r=0$. In a chosen nonzero minor multiply each vector coordinate independently by an indeterminate. The determinant is nonzero at the all-ones assignment, and has total degree at most $(h-1)r$. Retain only the variables of one monomial with nonzero coefficient, setting the others to zero. The surviving polynomial is nonzero and has a nonzero evaluation over the infinite field. This uses at most $(h-1)r$ points on the vector axes, in addition to $r$ columns. Let $D$ contain just these points. If $r=N$, this proves the required assertion.

Suppose $r<N$. Adjoin one unused row $(i_*,j^*)$, placing it first, and a new first column. Introduce variables $u_{k,x}$ for $1\le k\le h$ and $x\notin D$. On axis $k<h$ replace only the vector with label $j_k^*$ by
\[
             v_{k,j_k^*}+\sum_{x\notin D}u_{k,x}e_x .
\]
Evaluate the final argument of the multilinear function in the new column at $\sum_{x\notin D}u_{h,x}e_x$. Whenever the $h$ fresh coordinate supports are disjoint, the determinant is zero. Indeed, expanding the new column gives a linear combination of minors of size $r+1$ for legitimate enlarged axes. The maximality is over all axes, including these enlargements.

Every monomial of this determinant with nonzero coefficient involves two variables $u_{k,x},u_{k',x}$ with the same $x$ and different $k,k'$. Otherwise restrict to the variables of that monomial. Their supports are disjoint across axes and the restricted polynomial vanishes everywhere, contradicting infinitude of the field. Consequently the determinant vanishes identically after the substitution $u_{k,a}=z x_a$ into $\A(E\setminus D,K)[z]$, where $z$ is an ordinary indeterminate and $x_a$ denotes the square-zero variable for point $a$. Each forbidden pair contributes $x_a^2=0$.

Write $M(z)$ for the substituted matrix and $S$ for the $K$-subalgebra generated by the coefficients of $z^a$, $1\le a<h$, in its entries. There are at most $(h-1)(r+1)^2$ such coefficients, homogeneous of their indicated degrees. The constant entries are scalars. In every old column the degree in $z$ is at most $h-1$. In the new column the coefficient of $z^h$ in a row $(i,j)$ is
\[
                1_{j=j^*}\,h!\,(U_i)_{-D}.
\]
Indeed, the top term must use a new point in every slot. Repeated points give zero and every set of $h$ distinct fresh points occurs in all $h!$ orders.

In $[z^h]\det M(z)=0$ all contributions except those using such a top term belong to $S$. The remaining terms are precisely the expansion along the first column with its entries replaced by their top coefficients and all other entries replaced by their constants. The coefficient of $(U_{i_*})_{-D}$ is $h!$ times the nonzero old minor. No other row with label $j^*$ has index $i_*$. Division gives the asserted subalgebra membership. This includes $h=1$, with no lower generators, and $r=0$, with old minor one.
\end{proof}

\section{Full rank implies a nonzero top product}
Let $p>0$ be the characteristic and let $q\ge1$, $L\ge0$ be integers. For a family of at most $t$ forms with degrees between $1$ and $d$, write $\G_L(q,b)$ if, after any deletion of at most $bp$ points, each degree group has a full-rank witness of width $q$ on at most $L$ remaining points. An empty group has the empty witness. We keep $q,L$ fixed while lowering the degrees.
\begin{proposition}\label{lin:top}
Define $q_0(t)=1$, $b_0(t,L)=0$. For $d\ge1$ put $t'=dt^3$ and set
\begin{equation}\label{lin:qb}
\begin{aligned}
 q_d(t)&=\max\{q_{d-1}(t'),dt^2+t\},\\
 b_d(t,L)&=dt+t+(d-1)\bigl(b_{d-1}(t',L)+1\bigr)L .
\end{aligned}
\end{equation}
If $q\ge q_d(t)$ and the family satisfies $\G_L(q,b_d(t,L))$, then
\begin{equation}\label{lin:topclaim}
                  \prod_{i=1}^l U_i^{p-1}\ne0 .
\end{equation}
\end{proposition}
\begin{proof}
Write $b=b_d(t,L)$ and $b'=b_{d-1}(t',L)$ for $d\ge1$. At $d=0$ the family is empty.

Full-rank witnesses persist under field extension, and nonvanishing
over an extension implies nonvanishing over the original field. We
may work over the algebraic closure and induct on $d$. The empty
family has product one, so assume $1\le l\le t$.

\subsection*{A minimal vanishing monomial}
Suppose \eqref{lin:topclaim} fails. Choose $0\le\alpha_i\le p-1$ with
$U^\alpha=0$ and $|\alpha|$ minimal. The vector $\alpha$ is nonzero.
For the unit multi-indices $\epsilon_i$ define
\[
 W_i=\begin{cases}
 \alpha_i U^{\alpha-\epsilon_i},&\alpha_i>0,\\
 0,&\alpha_i=0.
 \end{cases}
\]
For $\alpha_i>0$, minimality and $\alpha_i<p$ give $W_i\ne0$.
Choose such an $i_0$ and a set $X$ with $W_{i_0}(X)\ne0$. Then
\begin{equation}\label{lin:xbound}
 |X|=\sum_i\alpha_i\deg U_i-\deg U_{i_0}\le dt(p-1)-1 .
\end{equation}
For $T\cap X=\emptyset$ and a vector $v$ supported on $T$ put
\[
 L_i(v)=\sum_{x\in T}v(x)(U_i)_T^{[\{x\}]}.
\]
Taking single-point sections of $U^\alpha=0$ and forming their linear
combination gives
\begin{equation}\label{lin:jac}
 \sum_i L_i(v)(W_i)_{-T}=0.
\end{equation}
Indeed, by \eqref{lin:link} the point is supplied by exactly one
factor, while all other factors are deleted on $T$. This argument uses
the section identity, so no ordinary differentiation on a square-zero
quotient is needed.

\subsection*{The linear columns}
Reorder so that the first $r$ forms are linear and the remaining
$u=l-r$ are nonlinear. By \eqref{lin:xbound} and the full-rank
condition there are $r$ points $P$ outside $X$ on which the linear
forms have invertible coefficient matrix. For $r=0$ use the empty
matrix. If $u=0$, use $T=P$ and the coordinate directions in
\eqref{lin:jac}. Invertibility forces all $(W_i)_{-P}$ to vanish,
contradicting the coefficient at $X$. This also proves the base case
$d=1$.

\subsection*{Disjoint witnesses for the induction}
Now $u>0$ and $d\ge2$. Set
\[
 c=dt,\qquad R=cu,\qquad R+r\le dt^2+t\le q.
\]
Choose $b'p+1$ witnesses for each degree $h=2,\ldots,d$, avoiding $X\cup P$ and all earlier witnesses. Use $\G_L(q,b)$ at each step. The number of points reserved throughout is bounded by
\[
 |X|+r+(d-1)(b'p+1)L
 \le dtp+t+(d-1)(b'+1)pL\le bp .
\]

Let $T$ be the union of
$P$ and the first-axis point sets of all these witnesses. Their other
axes, including the final columns, lie outside $X\cup T$.

\subsection*{Common directions for all witnesses}
Let $D\subseteq K^T$ be the common kernel of $L_i$ for $i\le r$.
We seek $v_1,\ldots,v_R\in D$ such that
\begin{equation}\label{lin:nextfamily}
 B_{ai}=(L_i(v_a))_{-X},
 \qquad 1\le a\le R,\quad r<i\le l,
\end{equation}
satisfy $\G_L(q,b')$ on $E\setminus(X\cup T)$. The forms in
\eqref{lin:nextfamily} already have no coordinates in $T$.

Fix one witness for a nonempty degree-$h$ group of size $a_h$. Its $q$ first-axis vectors
are independent, since otherwise fixing a form and the other axis
labels would give a dependence of rows. Their span intersects $D$ in
dimension at least $q-r\ge R$. Choose $R$ independent vectors in that
intersection, supported on this first axis, and set all other
$T$-coordinates to zero. On the remaining $h-2$ vector axes retain
all $q$ vectors, and retain the full final axis. Disjointness
of the axes shows that the matrix of the forms in
\eqref{lin:nextfamily} for these choices is obtained from the witness
matrix by taking the indicated row combinations on the first axis.
For each fixed form and fixed tuple of other labels, the combination
matrix has row rank $R$. Different such groups use disjoint original
rows, so all $R a_h q^{h-2}$ resulting rows are independent. This
includes $h=2$, when there are no other vector axes.

For each witness fix a minor certifying this rank. Its determinant is
a polynomial on $D^R$ and the preceding choice shows that it is not
identically zero. We may now allow vectors supported anywhere in $T$.
The product of the finitely many determinant polynomials is nonzero
on the linear space $D^R$ as a polynomial. Since $K$ is infinite, there
is a common choice for which all the minors are nonzero. Empty degree groups impose no conditions.

Delete any at most $b'p$ points from $E\setminus(X\cup T)$. For each
$h$, at least one of its $b'p+1$ disjoint witnesses retains all its
remaining axes and final columns. The minor fixed for that witness
still uses only retained coordinates and is nonzero. This establishes
$\G_L(q,b')$ for \eqref{lin:nextfamily}.

\subsection*{Determinants and the top product}
There are $Ru=dt u^2\le t'$ forms in \eqref{lin:nextfamily}, of
degrees between $1$ and $d-1$. The inductive hypothesis gives
\begin{equation}\label{lin:nonzero}
 \prod_{a=1}^R\prod_{i=r+1}^l B_{ai}^{p-1}\ne0.
\end{equation}
Partition the $R$ rows into $c$ groups of size $u$. Before deletion
of $X$, let $D_j$ be the square matrix of the $L_i(v_a)$ for group
$j$ and the last $u$ columns, and write $\Delta_j=\det D_j$. For
each group add the $r$ coordinate directions on $P$ to
\eqref{lin:jac}. The resulting homogeneous system has matrix
\[
 \begin{pmatrix} A & *\\ 0&D_j\end{pmatrix},
 \qquad \det A\in K\setminus\{0\},
\]
and unknown column $((W_i)_{-T})_i$. The lower-left block vanishes
because $v_a\in D$. Left multiplication by the adjugate, followed by
cancellation of the nonzero scalar $\det A$, gives
$\Delta_j(W_{i_0})_{-T}=0$. No invertibility of $\Delta_j$ is needed.

We have $(W_{i_0})_{-T}(X)\ne0$ and $c(p-1)\ge |X|+1$ by
\eqref{lin:xbound}. Lemma~\ref{lin:mixed}, with repetitions, gives
\begin{equation}\label{lin:detzero}
 \prod_{j=1}^c ((\Delta_j)_{-X})^{p-1}=0 .
\end{equation}
Each $(\Delta_j)_{-X}$ is the determinant of the corresponding
$B$ block by the deletion homomorphism. Multiply
\eqref{lin:detzero} by the product of the $(p-1)$st powers of all
off-diagonal entries in each block. Every $B_{ai}$ has positive
degree, so $B_{ai}^p=0$ by Frobenius. In the determinant expansion any
nonidentity permutation uses an off-diagonal entry, which is already
present to power $p-1$ in the multiplier. Such a summand vanishes.
The identity terms have coefficient one and leave precisely the
product in \eqref{lin:nonzero}. This is a contradiction. For $u=1$ the
off-diagonal product is empty and the same argument applies.
\end{proof}

\section{Finite elimination and a uniform linear bound}\label{lin:end-sec}
\subsection{A characteristic-dependent estimate for the first support}
\begin{proposition}\label{lin:pbound}
Fix $m\ge1$. If $E$ is finite, $p>m+n$, and $F,G$ form a nonzero
zero product of degrees $m,n$, there is an integer $L_m$ depending
only on $m$ such that $\tr(F)\le L_m p$.
\end{proposition}
\begin{proof}
Maintain a deleted set $S$ and an expression on its complement
\[
 F_{-S}=h(U_1,\ldots,U_t).
\]
Each $U_i$ has a specified degree $d_i$ between $1$ and $m$, and the
ordinary polynomial $h$ is homogeneous of weight $m$ for weights
$d_i$. Initially $S=\emptyset$, $U_1=F$, $h(z)=z$. Stop if $F_{-S}=0$.
Otherwise $h$ is nonzero as a formal polynomial and has ordinary
total degree at most $m$.

\subsection*{Full rank is impossible}
Continue over the algebraic closure. Take $q=q_m(t)$, $N=tq^{m-1}$, $L=mN$ and $b=b_m(t,L)$.
If the family satisfies $\G_L(q,b+1)$, choose by
\eqref{lin:minimum} a nonzero section $G'$ of degree $e\le n$ with
$F_{-S}G'=0$. Choose $Y$ with $G'(Y)\ne0$. Since $|Y|=e<p$,
deleting $Y$ leaves $\G_L(q,b)$ valid. Proposition~\ref{lin:top} gives
$\prod_i((U_i)_{-Y})^{p-1}\ne0$. Lemma~\ref{lin:dual} and
$m+e<p$ imply $h(U)G'\ne0$, a contradiction.

\subsection*{Deletion and reduction of degree}
There is consequently a further deletion of at most $(b+1)p$ points after which a nonempty degree-$j$ group has no witness of width $q$ on at most $L$ points. For $a_j$ generators its matrix has $N_j=a_j q^{j-1}\le N$ rows. If it had full rank, Lemma~\ref{lin:failure} would compress the witness to at most $jN_j\le L$ points. Hence its maximum rank $r$ is less than $N_j$. Since $j!$ is invertible, the same lemma allows deletion of at most another $jr\le L$ points and replacement of one generator using the others and at most $(j-1)(r+1)^2$ lower-degree generators.

Restrict the remaining generators and include the new ones. The restricted $F$ belongs to their subalgebra. In any representing polynomial retain only the monomials of weight $m$. Indeed, each other weight contributes only to its own homogeneous component, and the represented form has degree $m$. This also shows that the new polynomial has ordinary degree at most $m$. A zero restriction ends the process.

\subsection*{A budget independent of the field}
For fixed $m$ and $t$ use $N,L,b$ as above and put
\[
 B_m(t)=m(N+1)^2,\qquad D_m^*(t)=b+L+1 .
\]
Each step costs at most $D_m^*(t)p$ deletions. For a vector $a=(a_m,\ldots,a_1)$ of generator counts let $t=\sum a_i$. Allow a successor $a'$ whenever some $a_j$ decreases, the higher coordinates are unchanged, and $a'_i\le a_i+B_m(t)$ for each $i<j$. This finite set includes every actual step. It is ordered strictly downwards in lexicographic order. Define
\begin{equation}\label{lin:budget}
 \Lambda(a)=D_m^*(t)+\max_{a'\prec a}\Lambda(a'),\qquad
 L_m=\Lambda(1,0,\ldots,0).
\end{equation}
Here $a'\prec a$ means an allowed successor, and the maximum of an empty family of nonnegative integers is taken to be zero. This is a well-founded recursion. In any descending sequence the highest coordinate would stabilize, then the next would stabilize, and so on, precluding an infinite sequence. When all counts are zero the only representable form of positive weight is zero. Summing the deletion costs along the path bounds the final size of $S$ by $L_mp$ and proves the proposition.
\end{proof}

\subsection{Matching induction in large characteristic}
We use the matching argument of \cite[Sections~2--3]{CaiLinear} with
the integers to be cancelled recorded explicitly. Define
$M_0=0$ and $M_d=2+dM_{d-1}$. For a nonzero zero product of degrees
$d,n$, if the characteristic is zero or $p>d!n+1$, any finite
matching in the first support has size at most $M_dn$.

We induct on $d$. A nonzero degree-zero factor is an invertible scalar,
so that case cannot occur. Choose $Y$ with $G(Y)\ne0$. At most $n$
matching edges meet $Y$. By the power form of
Lemma~\ref{lin:mixed}, $H=F_{-Y}$ satisfies $H^{n+1}=0$. If $H=0$,
there are no remaining edges. Otherwise take the largest $s$ with
$H^s\ne0$, so $1\le s\le n$. Choose $X$ with $H^s(X)\ne0$, giving
$|X|=ds$. At most $s$ of the remaining matching edges lie wholly in
$X$.

For each other remaining edge $D_j$ choose $x_j\in D_j\setminus X$.
Let $T$ be the set of marked points and $R_j=D_j\setminus\{x_j\}$.
The matching property ensures $R_j\cap T=\emptyset$. If there are
no such edges we are done. Put $W=(H_{-T})^s$, so $W(X)\ne0$.
Taking singleton sections of $H^{s+1}=0$ gives
\[
 (s+1)H_T^{[\{x\}]}W=0\qquad(x\in T).
\]
We may cancel $s+1$, since $s+1\le n+1\le d!n+1$.
A linear combination $V$ of these links can be chosen so that
$V(R_j)\ne0$ for all $j$. Each condition excludes a proper hyperplane
because the coefficient corresponding to $x_j$ is nonzero. Over an
infinite extension the finitely many conditions can be met together.

Now $VW=0$ and $W\ne0$. For $d=1$, $V$ would be a nonzero scalar,
a contradiction. For $d\ge2$, the nonempty sets $R_j$ form a matching
of $V$. The induction uses degrees $d-1,ds$ and its characteristic
condition holds because
\[
 (d-1)!\,ds+1=d!s+1\le d!n+1.
\]
The number of edges is at most
$n+s+M_{d-1}ds\le M_dn$, completing the induction.

\subsection{Uniform conversion, infinite ground sets and the second support}
Put
\begin{equation}\label{lin:C}
 \begin{aligned}
 D_m&=\max\{M_m,(m!+1)L_m\},\\
 C_0&=0,\qquad C_m=C_{m-1}+mD_m.
 \end{aligned}
\end{equation}
If the characteristic is zero or $p>m!n+1$, the matching induction
gives the bound $M_mn$ for a matching in the first support. If
$m+n<p\le m!n+1$, Proposition~\ref{lin:pbound} gives, on a finite
ground set,
\[
 \tr(F)\le L_mp\le L_m(m!n+1)\le(m!+1)L_m n .
\]
A transversal meets at most one edge of a matching per point. Thus in
both ranges any finite matching has at most $D_mn$ edges.

On an infinite ground set restrict both forms to the finite union of
the matching edges and one support set of $G$. For a nonempty
matching both restricted forms remain nonzero, and restriction
preserves the zero product. The finite bound applies. The empty
matching needs no argument.

The realizable finite matching sizes form a bounded set of
nonnegative integers, so a maximum matching exists. Let $T$ be the
union of its edges. Then $|T|\le mD_mn$ and $F_{-T}=0$, since otherwise
one more edge could be added. If $G_{-T}=0$, $T$ covers both supports.
Otherwise choose an inclusion-minimal $J\subseteq T$ for which
$F_T^{[J]}\ne0$. Such a section exists, and $J$ is nonempty.
Equation~\eqref{lin:link} gives
\[
 F_T^{[J]}G_{-T}=0,\qquad 1\le m-|J|\le m-1 .
\]
The first factor cannot be a nonzero scalar since $G_{-T}\ne0$.
Hence this branch cannot occur when $m=1$. By outer induction on
$m$, the condition $p>m+n$ implies the required condition for degrees
$m-|J|,n$. A further at most $C_{m-1}n$ points outside $T$ cover
$G_{-T}$. Together with \eqref{lin:C} this gives a common transversal
of size at most $C_mn$.

Together with the examples of Section~2 this proves Theorem~\ref{thm:A}. In particular the constants in \eqref{lin:C} depend on $m$ alone. The proof of the upper bound did not require $|E|\ge m+n$.

\section{A linear bound with one quadratic factor}\label{b:sec}

We prove the upper bound in Theorem~\ref{thm:B}. Let $P,Q$ be nonzero forms of degrees $2,n$ on $E$ with $PQ=0$, where $n\ge1$. Assume that $K$ has characteristic zero or characteristic $p>n+2$. We may work over an algebraic closure of $K$ throughout the upper-bound argument. This gives an infinite field, preserves every coefficient identity and leaves both supports unchanged. A set of points covering the supports after extension therefore works over $K$.

The coefficient test in Lemma~\ref{lem:delete} gives $(P_{-Y})^{n+1}=0$ for every $Y\in\supp Q$. This alone gives no uniform bound on the graph of the restricted quadratic when $n+2<p\le 2n+2$. Indeed, on arbitrarily many points the square of the sum of the variables has complete support and its $(n+1)$st power vanishes. We use the last nonzero power to control the directions of a family of columns. We then return to $PQ=0$ to bound the size of a single direction class.

\subsection{Injectivity and two ways of completing a cover}

For a finite $S\subseteq E$ write $F|_S$ for the form retaining just the terms contained in $S$. Restriction commutes with products. We use the following special case of the inclusion-matrix theorem \cite[Theorem~2]{Wilson}. The proof follows the counting and inclusion--exclusion argument of \cite[Lemma~3, p.~5]{HadQ}, with successive one-point deletions to display the divisors.

\begin{lemma}\label{b:layer}
Let $e\ge0$, $h\ge1$ and $|S|\ge2e+h$. Suppose the characteristic is zero or exceeds $e+h$. On the $h$-subsets of $S$ let a form $F$ of degree $h$ have coefficients
\[
 F(I)=c\prod_{i\in I}a_i,\qquad c\ne0,\qquad a_i\ne0\ \ (i\in S).
\]
For a form $G$ of degree $e$, if $(FG)|_S=0$, then $G|_S=0$.
\end{lemma}

\begin{proof}
Fix an $e$-set $T\subseteq S$ and choose $V$ with $T\subseteq V\subseteq S$ and $|V|=2e+h$. Put $g(I)=G(I)/\prod_{i\in I}a_i$ for $I\subseteq V$ of size $e$, and define
\[
 B(U)=\sum_{\substack{I\subseteq U\\ |I|=e}}g(I)\qquad (U\subseteq V).
\]
For $|U|=e+h$, division of $(FG)(U)$ by $c\prod_{i\in U}a_i$ gives $B(U)=0$. For $|U|>e+h$ we have
\[
 \sum_{x\in U}B(U\setminus\{x\})=(|U|-e)B(U),
\]
since each $I$ survives exactly $|U|-e$ deletions. This integer is positive and at most $e+h$, so induction gives $B(U)=0$ whenever $|U|\ge e+h$. For every $C\subseteq T$ this applies to $U=V\setminus C$. Hence
\[
 0=\sum_{C\subseteq T}(-1)^{|C|}B(V\setminus C)=g(T).
\]
Indeed, the multiplier of $g(I)$ is the alternating sum over the subsets of $T\setminus I$, which vanishes unless $I=T$. This also covers $e=0$.
\end{proof}

View $\supp P$ as a graph. We recall the completion argument of \cite[Lemmas~4.1 and~6.1]{CaiLinear}, also used in \cite[Lemma~12, p.~13]{HadQ}. The second part below will save the additional $n+1$ points when the surviving graph has few nonisolated vertices.

\begin{lemma}\label{b:completion}
Let $D$ be finite. If $P_{-D}=0$, then $\tr(P,Q)\le |D|+n+1$. If $P_{-D}\ne0$ and all its edges are contained in a finite set $U$, then $D\cup U$ is a common transversal.
\end{lemma}

\begin{proof}
In the first case shrink $D$ to an inclusion-minimal vertex cover $C$. If $Q_{-C}=0$ we are done. Otherwise choose $i\in C$, possible since $P\ne0$. The linear form $L$ of edges from $i$ to the complement of $C$ is nonzero by minimality. Taking the coefficient of $x_i$ in the variables of $C$ in $PQ=0$ gives $LQ_{-C}=0$, since $P_{-C}=0$.

If at most $n+1$ points support $L$, take them all. A term of $Q_{-C}$ avoiding them would give a unique nonzero contribution to the product on adjoining any point supporting $L$. Otherwise take any $n+1$ such points. If a term $J$ of $Q_{-C}$ avoids them, Lemma~\ref{lem:delete} gives $(L_{-J})^{n+1}=0$. The coefficient on the selected points is $(n+1)!$ times a product of nonzero weights, a contradiction.

In the second case a term of $Q_{-D}$ disjoint from $U$, together with any edge of $P_{-D}$, gives a unique nonzero contribution to $P_{-D}Q_{-D}=0$. This proves the claim.
\end{proof}

\subsection{Pairs of independent columns}\label{b:subpairs}

The next obstruction uses both the degree of a common annihilator and the location of one of its coefficients. For linear forms $L_a$ indexed by a finite subset $T$ of $E$, write $\lambda_i=(L_a(\{i\}))_{a\in T}$. We call a column active if it is nonzero. An independent pair consists of two linearly independent columns.

\begin{lemma}\label{b:pair}
Let $1\le s\le n$. Suppose $W$ has degree $2s$, $W(X)\ne0$ and $L_aW=0$ for every $a\in T$. Outside $X$ it is impossible to choose $2s-1$ disjoint independent pairs and one further active column.
\end{lemma}

\begin{proof}
Suppose the pairs are $(u_i,v_i)$, $1\le i\le 2s-1$, and the extra point is $j$. For linear forms write $M[x]=M(\{x\})$. Choose a linear combination $M$ of the rows $L_a$ that is nonzero at $j$, at every $u_i$, and at every active column of $X$. Each requirement excludes just one proper hyperplane of the coefficient space. A finite union of these cannot cover that space over an infinite field, since the product of the corresponding nonzero linear polynomials is nonzero and cannot vanish identically. Next choose a combination $L$ such that
\begin{equation}\label{b:delta}
 \delta_i=L[u_i]M[v_i]-L[v_i]M[u_i]\ne0\qquad (1\le i\le 2s-1).
\end{equation}
For each $i$ the rows restricted to $(u_i,v_i)$ span $K^2$ by independence of the columns. Since $M[u_i]\ne0$, the condition $\delta_i=0$ again cuts out a proper hyperplane. Both $L$ and $M$ annihilate $W$.

Restrict to $X$, the paired points and $j$. Following the paired substitution in the proof of \cite[Lemma~5, p.~5]{HadPair}, use a different square-zero variable $y_i$ for each pair and put
\[
 x_{u_i}\longmapsto M[v_i]y_i,\qquad
 x_{v_i}\longmapsto -M[u_i]y_i .
\]
This preserves multiplication because the images commute and square to zero. The two resulting linear forms are $A+L_0$ and $M_0$, where $A=\sum_i\delta_i y_i$ and $L_0,M_0$ use only the variables on $X\cup\{j\}$. In the image of $W$ the coefficient on $X$ is still $W(X)$, since a term involving a paired point either disappears or contains a $y_i$.

Put $Z=\{x\in X:M[x]=0\}$ and $z=|Z|$. All columns in $Z$ are zero by the choice of $M$, so neither linear form involves these variables. Extract the coefficient of $x_Z$ in the variables of $Z$ from the image of $W$, obtaining a form $U$ of degree $2s-z$. Its coefficient on $X\setminus Z$ is nonzero. Taking the same coefficient in the two products gives
\[
 (A+L_0)U=M_0U=0.
\]
Let $U_d$ be the nonzero component of $U$ of highest total degree $d$ in the $y_i$. Comparing degrees $d+1$ and $d$, respectively, gives $AU_d=M_0U_d=0$. If $d\le s-1$, then $2d+1\le2s-1$ and the first equality contradicts Lemma~\ref{b:layer} with $h=1$, applied coefficientwise in the old variables. Thus $d\ge s$. In the remaining old variables $U_d$ has degree
\[
 0\le e=2s-z-d\le s-z.
\]
In particular $z\le s$. The form $M_0$ is nonzero at all $2s-z+1\ge2e+1$ old points, including $j$. Fixing the $y_i$-monomials and using the second equality now contradicts the same lemma in degree $e$. In both applications the tested degree is at most $s$, so the required divisors are invertible.
\end{proof}

\begin{corollary}\label{b:classes}
Under the hypotheses of Lemma~\ref{b:pair}, in any set of columns outside $X$ there are at most $4s-2$ active columns, or all but at most $2s-2$ active columns lie on a single line through the origin.
\end{corollary}

\begin{proof}
Write $r=2s-1$. Assume there are at least $2r+1$ active columns and every direction class of active columns has at least $r$ active columns outside it. If a class has at least $r$ members, pair $r$ of them with $r$ from outside. Otherwise take any $2r$ active columns, order them in consecutive classes and pair position $i$ with position $i+r$ for $1\le i\le r$. No class meets both positions of a pair. In both cases one further active column remains, contrary to Lemma~\ref{b:pair}. The argument only selects finitely many columns.
\end{proof}

\subsection{Selecting rows on the support of a power}

Fix $Y\in\supp Q$ and write $H=P_{-Y}$. Suppose $H\ne0$. Since $H^{n+1}=0$, there is a largest $s\in\{1,\ldots,n\}$ with $H^s\ne0$. Choose $X$ with $w=H^s(X)\ne0$. Then $|X|=2s$ and $X\cap Y=\emptyset$. For distinct points put $h_{ij}=H(\{i,j\})$, taking zero on pairs meeting $Y$, and let $R=E\setminus(X\cup Y)$.

For $i\in R$ form the vector $v_i=(h_{ix})_{x\in X}$. Choose $T\subseteq R$ such that the vectors $v_a$, $a\in T$, form a basis for the span of all $v_i$, $i\in R$. This is possible even for infinite $R$, since $K^X$ has dimension $2s$. In particular $|T|\le2s$, with $T=\emptyset$ permitted. Put
\begin{equation}\label{b:rows}
 D=X\cup Y\cup T,\qquad W=(H_{-T})^s,\qquad
 L_a=\sum_{j\notin T}h_{aj}x_j\quad(a\in T).
\end{equation}
The notation for each row specifies its coefficients even when its support is infinite. We have $W(X)=w$, and the coefficient of $x_a$ in the $T$-variables of $H^{s+1}$ gives $(s+1)L_aW=0$ by \eqref{eq:link}. Hence $L_aW=0$. This common annihilator is the simultaneous-link construction of \cite[Lemma~2.2]{CaiLinear} in the quadratic case.

\begin{lemma}\label{b:matrix}
There is a symmetric matrix $(B_{ij})_{i,j\notin D}$ with $B_{ij}=P(\{i,j\})$ for $i\ne j$ such that, for $j,k\notin D$ and $t\in K$,
\begin{equation}\label{b:transfer}
 \lambda_j=t\lambda_k\quad\Longrightarrow\quad B_{ij}=tB_{ik}
 \qquad(i\notin D),
\end{equation}
where $\lambda_j=(h_{aj})_{a\in T}$ is the column of the rows in \eqref{b:rows}.
\end{lemma}

\begin{proof}
For $j\notin D$ define a linear functional on $K^X$ by
\[
 \varphi_j(v)=-\frac1w\sum_{x\in X}v(x)\,
   H^s\bigl((X\setminus\{x\})\cup\{j\}\bigr).
\]
For $i\in R$ with $i\ne j$, consider $H^{s+1}(X\cup\{i,j\})=0$. There are $s+1$ choices for the factor using $i$. The point paired with $i$ is $j$ or some $x\in X$. Dividing by $s+1$ gives
\[
 h_{ij}w+\sum_{x\in X}h_{ix}\,
 H^s\bigl((X\setminus\{x\})\cup\{j\}\bigr)=0.
\]
Thus $\varphi_j(v_i)=h_{ij}$. Define $B_{ij}=\varphi_j(v_i)$ also for $i=j$ on the indicated index set. Off the diagonal this gives the original coefficients of $P$, since $i,j\notin Y$. In particular $B$ is symmetric.

Every $a\in T$ differs from both $j$ and $k$. The hypothesis in \eqref{b:transfer} therefore gives $\varphi_j(v_a)=t\varphi_k(v_a)$ on the selected basis. This identity extends to its span and holds on every $v_i$ in question, including when $i=j$ or $i=k$.
\end{proof}

\subsection{The remaining graph and the joint cover}

\begin{lemma}\label{b:residual}
Suppose $D'\supseteq Y$ is finite and for some $c\ne0$ and weights $t_i$ we have
\[
 P(\{i,j\})=c\,t_it_j\qquad (i,j\notin D',\ i\ne j).
\]
Then at most $2n+1$ of the $t_i$ outside $D'$ are nonzero.
\end{lemma}

\begin{proof}
Otherwise choose a set $S$ of $2n+2$ such points and restrict $P,Q$ to $Y\cup S$. Expand there in the $Y$-variables as $\sum_{I\subseteq Y}x_I P^{[I]}$ and $\sum_{I\subseteq Y}x_I Q^{[I]}$, with coefficients on $S$. Since $Q^{[Y]}=Q(Y)\ne0$, choose $I$ of minimum size with $Q^{[I]}\ne0$. Every strict subset of $I$ has zero coefficient in the second expansion. The coefficient of $x_I$ in the product consequently gives
\[
 (P|_S)\,Q^{[I]}=0.
\]
The degree $e=n-|I|$ of $Q^{[I]}$ satisfies $2e+2\le |S|$. Lemma~\ref{b:layer} with $h=2$ forces $Q^{[I]}=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:B}]
If $H=0$, Lemma~\ref{b:completion} with $D=Y$ gives at most $2n+1$ points. Suppose $H\ne0$ and use \eqref{b:rows}. We have $|D|\le n+4s$. Apply Corollary~\ref{b:classes} to the columns indexed by $E\setminus D$.

If at most $4s-2$ of these columns are active, every edge of $P_{-D}$ lies among their indices. Indeed, a zero column $\lambda_j$ forces column $j$ of $B$ to vanish by \eqref{b:transfer} with $k=j$ and $t=0$. If $P_{-D}\ne0$, take the active indices together with $D$ by Lemma~\ref{b:completion}. If $P_{-D}=0$, use the first part of that lemma. The two costs are bounded respectively by
\[
 n+4s+(4s-2)\le 9n-2,\qquad
 n+4s+n+1\le 6n+1.
\]

In the other case choose an active column $\lambda_b$ in the indicated direction. Add to $D$ the indices of the at most $2s-2$ active columns outside this direction, obtaining $D'$ of size at most $n+6s-2$. Write $\lambda_j=t_j\lambda_b$ for all $j\notin D'$, using $t_j=0$ for a zero column. Symmetry and \eqref{b:transfer} give
\[
 P(\{i,j\})=B_{ij}=t_j B_{ib}=t_j B_{bi}=B_{bb}t_it_j
 \qquad (i,j\notin D',\ i\ne j).
\]
If the remaining graph has an edge, then $B_{bb}\ne0$. By Lemma~\ref{b:residual}, all remaining edges lie on at most $2n+1$ points. By Lemma~\ref{b:completion} these points together with $D'$ suffice. If the graph has no edges, complete $D'$ using the same lemma. The respective bounds are
\[
 n+6s-2+(2n+1)\le9n-1,\qquad
 n+6s-2+n+1\le8n-1.
\]
All bounds are at most $9n-1$ for $1\le s\le n$, and the initial bound $2n+1$ also suffices for every $n\ge1$.
\end{proof}

\section{Powers and the remaining bounds}
\subsection{The threshold for a single form}
Let $ke$ be admissible and let $F^e=0$. The zero form needs no points. Otherwise let $s$ be maximal with $F^s\ne0$, so $1\le s\le e-1$. Theorem~\ref{thm:A} applied to $F,F^s$ gives $\tr(F)\le C_k ks\le C_k k(e-1)$ since $k(1+s)\le ke$. For the lower bound take $e-1$ disjoint rows of $2k-1$ points and give weight one to all $k$-sets contained in a single row, zero elsewhere. Two such sets in the same row intersect, so every product of $e$ support monomials vanishes. Exactly $k$ points per row are necessary and sufficient.

Conversely suppose $0<p\le ke$. In the two-row construction of Section~2 take $b+k+1$ points per row. Set $a=\min(k,p-1)$ and $F=L^aD_{k-a}$. Its support avoids any proposed $b$-point cover in at least one edge. If $a=k$ then $ae\ge p$, and if $a=p-1$ then $ae\ge2(p-1)\ge p$. Hence $F^e=0$. This proves the claimed threshold for transversals.

A transversal of size $b$ bounds every matching by $b$. Conversely if all matchings have size at most $b$, take one of maximum size, allowing the empty matching. Its union has size at most $kb$ and must meet every support edge, since otherwise the matching could be enlarged. This proves both assertions about matchings, including for infinite supports.

\subsection{The quadratic estimate}
We adapt the simultaneous-link proof of \cite[Sections~2 and~5]{CaiLinear}. Suppose $2r+2$ is admissible, $q$ is quadratic and $q^{r+1}=0$. We can assume $q\ne0$ and extend scalars to an algebraic closure. Let $s$ be largest with $q^s\ne0$, so $1\le s\le r$, and choose $X$ of size $2s$ with $q^s(X)\ne0$.

\begin{lemma}\label{c:outside}
Let $T,V$ be disjoint finite sets outside $X$. If every $v\in V$ has a neighbor in $T$ in the graph of $q$, then $|V|\le2s$. Different points may use the same neighbor.
\end{lemma}
\begin{proof}
Write $W=(q_{-T})^s$. We have $W(X)=q^s(X)\ne0$. For $a\in T$ the coefficient of $x_a$ in the $T$-variables of $q^{s+1}$ is $(s+1)q^{[\{a\}]}_T W=0$. Since $s+1$ is invertible, all the indicated linear forms annihilate $W$. For each $v\in V$ at least one is nonzero there. The finite hyperplane argument of Lemma~\ref{b:pair} gives a linear combination $L$ nonzero at every $v\in V$. Lemma~\ref{lem:delete} applied to $LW=0$ gives $(L_{-X})^{2s+1}=0$. If $V$ contained $2s+1$ points, the coefficient on those points would be $(2s+1)!$ times the product of their nonzero coefficients. This is impossible since $2s+1\le2r+2$.
\end{proof}

In a finite matching outside $X$ place one endpoint per edge in $T$ and the other in $V$. The lemma bounds its size by $2s$. The union of a maximum matching therefore covers the graph outside $X$. Shrink this finite cover to an inclusion-minimal one, say $C$. For each $c\in C$ some neighbor lies outside $X\cup C$, or else removing $c$ leaves a cover. Take the chosen neighbors as $T$ and take $V=C$. Lemma~\ref{c:outside} now gives $|C|\le2s$, including the case $C=\emptyset$. Thus $X\cup C$ has size at most $4s\le4r$ and covers $q$.

This also proves the second upper bound of Theorem~\ref{thm:B}. When $2n+2$ is admissible, choose $Y\in\supp Q$. By Lemma~\ref{lem:delete}, $(P_{-Y})^{n+1}=0$. The preceding estimate gives a cover of $P_{-Y}$ of size at most $4n$. Adjoin $Y$ and apply Lemma~\ref{b:completion} to get $4n+n+(n+1)=6n+1$.

\subsection{Five-point blocks}
Assume the field contains $\omega$ of order three. The following block is used in \cite{CaiLinear,HadPair,HadQ}. Its three perfect matchings on four points are colored by $1,\omega,\omega^2$. See also the array in \cite[Eq.~(18), $b=1$]{Dita}. Put
\[
 \begin{aligned}
 D={}&x_0(x_1+x_2+x_3+x_4)+x_1x_2+x_3x_4\\
     &+\omega(x_1x_3+x_2x_4)+\omega^2(x_1x_4+x_2x_3).
 \end{aligned}
\]
On a four-set containing $0$ the sum of the three pairing products is $1+\omega+\omega^2=0$. On the other four-set it is $1+\omega^2+\omega^4=0$. Each coefficient in $D^2$ is twice this sum. Thus $D^2=0$ and its support is the complete graph on five points.

For Theorem~\ref{thm:C} take $q=D_1+\cdots+D_r$ on $r$ disjoint blocks. Every term of $q^{r+1}$ repeats a block, whereas $q^r=r!\prod_i D_i\ne0$ since $r!$ is invertible and the blocks are disjoint. Covering a complete graph on five points requires and permits four points. Thus $\tr(q)=4r$. This finishes Theorem~\ref{thm:C}. We do not claim equality over every field.

Finally assume only that $n+2$ is admissible. We give Hadfield's lower construction \cite{HadQ} in this range. A pair of disjoint blocks gives $P_i=D_{2i-1}+D_{2i}$ and $Q_i=D_{2i-1}-D_{2i}$ with $P_iQ_i=0$. The graph of $P_i$ requires eight points. For an odd last block write $D=R+x_0 L$ with $L=x_1+\cdots+x_4$. The coefficient of $x_0$ in $D^2$ gives $2RL=0$, hence $RL=0$. Use $R,L$ as an additional pair. The graph of $R$ is complete on four points and requires three, with $0$ isolated.

Take $\lfloor n/2\rfloor$ pairs of blocks and the extra pair if $n$ is odd. Sum the first factors to form $P$ and multiply the second factors to form $Q$. Disjointness makes both nonzero. They have degrees $2,n$, and each summand of $P$ annihilates $Q$. There are $5n\ge n+2$ points. Covering $P$ alone costs $8\lfloor n/2\rfloor+3(n\bmod2)=4n-(n\bmod2)$. This includes $n=1$, where the row construction is stronger. Theorem~\ref{thm:B} follows.

\section{Explicit estimates in degree three}
\begin{proof}[Proof of Corollary~\ref{cubic}]
Suppose $H$ is cubic and $H^{n+1}=0$, where $n\ge1$ and $p=0$ or $p>3n+2$. We claim that any matching of $H$ has size at most $28n-1$. There is nothing to prove when $H=0$. Take the largest $s$ with $H^s\ne0$, and a set $X$ with $H^s(X)\ne0$. At most $s$ matching edges lie in $X$. For each remaining edge mark one point outside $X$. If any such edge exists, the singleton-section argument of the matching induction produces a quadratic $V$ annihilating a nonzero form $W$ of degree $3s$. The residual pairs form a matching in $V$. Here $3s+2\le3n+2$. By Theorem~\ref{thm:B} a common transversal of $V,W$ uses at most $27s-1$ points. If necessary add isolated points to meet the size convention for $\tau_K$. The matching therefore has at most $s+(27s-1)\le28n-1$ edges. If all edges lie in $X$, the bound follows from $s\le n$.

For the single-form assertion use $n=e-1$ and take the union of a maximum matching, at a cost of at most $3(28n-1)$ points. For a zero product $FG=0$ of degrees $3,n$, delete a support set $Y$ of $G$. At most $n$ edges of a matching in $F$ meet $Y$, and $(F_{-Y})^{n+1}=0$ by Lemma~\ref{lin:mixed}. A maximum matching of $F$ thus has at most $29n-1$ edges. Its union covers $F$ and costs at most $87n-3$ points. If a residual pair remains, its first degree is one or two. For degree one the large-characteristic matching induction and completion give $2n$. For degree two Theorem~\ref{thm:B} gives $6n+1$, since $3n+2\ge2n+2$. The total is at most $93n-2$. Finally, when $p=0$ or $p>6n+1$ the large-characteristic induction alone gives matching factors $2,6,20$ and consecutive common-cover bounds $2n,14n,74n$.
\end{proof}

\section*{Formal verification and reproducibility}
The supplement contains a Lean~4.35.0 project with a pinned Mathlib revision. A form is a function on finite subsets, extended by zero outside the specified degree. For a proposed bound $b$, the predicates \id{Joint} and \id{Single} assert the corresponding universal covering statements. The finite-range conclusions include an \id{IsLeast} assertion. In the excluded range the code proves that no natural number is a bound. This distinction avoids assigning an extremal value to the infimum of the empty set of natural numbers.

\begin{center}\small
\begin{tabular}{@{}lp{.65\linewidth}@{}}
\toprule
Statement & Declarations in \id{Pouzet.Consequences}\\
\midrule
Theorem~\ref{thm:A} & \id{linearJoint}, \id{uniformInField}, \id{jointUnbounded}\\
Theorem~\ref{thm:B} & \id{quadraticJoint}\\
Theorem~\ref{thm:C} & \id{linearPower}, \id{powerUnbounded}, \id{quadraticPower}\\
Corollary~\ref{cubic} & \id{cubicJoint}, \id{cubicPowerAdmissible}\\
\bottomrule
\end{tabular}
\end{center}

In \id{Uniform.SQ}, the lemma \id{full\_rank\_top\_any} proves the top-product assertion in all positive characteristics. It uses the block construction \id{blocks\_of\_robust} and extension of scalars. We prove \id{Uniform.FromFailure.rank\_failure} over infinite fields and apply it over an algebraic closure. The final bounds have no rank or elimination hypothesis. The \href{https://github.com/caixianzhou/uniform-transversals/tree/v1}{versioned GitHub supplement} contains the full Lean project and kernel replay instructions.

\section*{Author contributions and AI use}
Enzhe Cai selected the research questions and directed the project. Miya Cai and Xianzhou Cai participated in discussions of some of the questions. OpenAI ChatGPT and Codex agents generated most of the mathematical development, proof text, translation and Lean code. They also carried out literature searches, adversarial checks, debugging and verification runs. No part of this version has been checked and understood by a human. The kernel checks establish the formal statements. Correspondence with the exposition, bibliographic claims and priority require separate assessment.

\begingroup
\renewcommand{\baselinestretch}{1.0}
\endgroup

\end{document}